\documentclass[11pt]{article}
\usepackage[margin=0.92in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\dd}{\mathrm d}
\title{A uniform low-frequency branch of the Kerr Mano--Suzuki--Takasugi recurrence near extremality}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ \small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\quad ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For the gravitational mode $s=-2$, $\ell=m=2$ of subextremal Kerr, we prove that the actual Mano--Suzuki--Takasugi recurrence has a bilateral minimal solution at a renormalized angular momentum $\nu=2-107\epsilon^2/210+O(\epsilon^3)$, with a common low-frequency interval and remainder constant as the spin approaches extremality. After removing inverse powers of the horizon separation, the two infinite tails are analytic contractions. The six remaining sites form a matched tridiagonal determinant with two singular rows. Scaling those rows and canceling their coupled poles yields a simple-root equation for the rescaled displacement $d=(\nu-2)/\epsilon^2$, to which a uniform Rouch\'e argument applies. The second-order coefficient is known from fixed-spin perturbation theory; the result here is actual minimal-solution existence and a rigorous uniform remainder, not a bound on scattering amplitudes or on the extremal-coordinate recurrence.
\end{abstract}

\section{Physical recurrence and statement}
The analytic solutions of the radial Kerr Teukolsky equation due to Mano, Suzuki and Takasugi (MST) are organized by a renormalized angular momentum $\nu$ \cite{mst,sasaki}. Convergence of the MST expansions uses a solution minimal in both directions of an infinite three-term recurrence. The low-frequency coefficient of $\nu$ is known at fixed subextremal spin, but formal order counting does not by itself supply a common frequency interval when the two horizons approach one another. We prove such an interval for one fixed gravitational mode using the actual recurrence. This avoids assuming a convergent fixed-spin perturbative germ at the outset.

Fix $M>0$, $\chi=a/M\in[0,1)$, $k=\sqrt{1-\chi^2}>0$, $\epsilon=2M\omega$, and $s=-2$, $\ell=m=2$. We use the mode convention $e^{-i\omega t+im\phi}$ and the dimensionless Boyer--Lindquist coordinate $x=r/M$. Put
\[
 D=(x-1)^2-k^2,\quad K=\tfrac\epsilon2(x^2+\chi^2)-m\chi,\quad
 c=\chi\epsilon/2 .
\]
In the MST normalization the physical homogeneous radial equation is
\begin{equation}
 D R''+(s+1)D'R'+
 \left[\frac{K^2-2is(x-1)K}{D}+2is\epsilon x-\lambda\right]R=0 ,
 \label{radial}
\end{equation}
where the prime denotes $\dd/\dd x$ and $\lambda=E(c)-s(s+1)-2mc+c^2$; $E(c)$ is the regular angular eigenvalue with $E(0)=6$. The physical angular equation is
\[
 \frac{1}{\sin\theta}(\sin\theta\,S')'+
 \left[c^2\cos^2\theta-2sc\cos\theta
 -\frac{(m+s\cos\theta)^2}{\sin^2\theta}+E(c)-s^2\right]S=0 ,
\]
with prime now denoting $\dd/\dd\theta$. These are the conventions of \cite[Eqs.~(1.2)--(1.4)]{mst}; in particular the radial sign of $\lambda$ is negative.

Write $L=n+\nu$ and $h=\epsilon-2\chi$, so $k\tau=h$ in the usual MST notation. The exact MST recurrence is
\begin{equation}
 \alpha_n a_{n+1}+\beta_n a_n+\gamma_n a_{n-1}=0 ,
 \label{rec}
\end{equation}
with coefficients \cite[Eqs.~(2.8)--(2.10)]{mst}
\begin{subequations}\label{coeff}
\begin{align}
 \alpha_n&=i\epsilon\frac{((L-1)^2+\epsilon^2)[k(L+1)+ih]}
                           {(L+1)(2L+3)},\\
 \gamma_n&=-i\epsilon\frac{((L+2)^2+\epsilon^2)[kL-ih]}
                           {L(2L-1)},\\
 \beta_n&=L(L+1)-\lambda-2+\epsilon^2+
       \epsilon h\left(1+\frac{4+\epsilon^2}{L(L+1)}\right).
\end{align}
\end{subequations}
The apparent $k^{-1}$ of $\tau$ has canceled exactly, without approximating $\lambda$ or changing the recurrence. For a tail solution $a$, minimality at an end means $a_n/b_n\to0$ at that end for any linearly independent solution $b$ of the same recurrence. The proof below constructs the physical low-frequency branch with $\nu$ near $2$ and negative displacement, not a relabeled solution near a different integer.

\begin{theorem}\label{main}
There are constants $\epsilon_*>0$ and $C<\infty$ independent of $\chi\in[0,1)$ such that for every real $0<|\epsilon|<\epsilon_*$, the recurrence \eqref{rec}--\eqref{coeff} has a real branch $\nu$ satisfying
\begin{equation}
 \left|\nu-2+\frac{107}{210}\epsilon^2\right|
       \le C|\epsilon|^3 .
 \label{estimate}
\end{equation}
It admits a solution with $a_0=1$ minimal as $n\to+\infty$ and as $n\to-\infty$. The branch is unique in a fixed sufficiently small disk in $(\nu-2)/\epsilon^2$ centered at $-107/210$.
\end{theorem}

The coefficient in \eqref{estimate} agrees with the fixed-spin second-order MST result \cite[Eq.~(5.2)]{mst}, but the proof gives existence and uniformity directly. The estimates stated as $O(\cdot)$ below are uniform in real $0\le\chi\le1$ and in the specified auxiliary complex disks unless noted otherwise. We include $\chi=1$ only in coefficient bounds, never in the claimed physical recurrence.

\section{Angular analyticity and the two genuine infinite tails}
In the fixed $s,m$ angular sector the spherical operator $H_0$ is self-adjoint with discrete simple eigenvalues $j(j+1)$, $j\ge2$, and the perturbation in eigenvalue form is $V(c)=2sc\cos\theta-c^2\cos^2\theta$. On the circle $|z-6|=2$ the resolvent of $H_0$ has norm at most $1/2$. The bounded perturbation satisfies $\|V(c)\|\le4|c|+|c|^2$. Thus for $|\epsilon|\le1/4$ (and on a fixed larger open disk) the Riesz projection from the Neumann resolvent series is analytic, rank one, and picks out the genuine physical angular branch $E(c)$. Its bounded analytic dependence gives uniform Cauchy estimates for its Taylor coefficients and remainders.

For clarity, the first two coefficients can be computed directly. Let $Y$ be the normalized $s=-2$, $\ell=m=2$ spherical harmonic in the fixed sector. The standard spin-weighted spherical-harmonic multiplication rule for $\cos\theta$ gives diagonal entry $-ms/[\ell(\ell+1)]=2/3$, only an upper neighboring component with squared magnitude
\[
 \frac{((\ell+1)^2-m^2)((\ell+1)^2-s^2)}
 { (\ell+1)^2(2\ell+1)(2\ell+3)}=\frac5{63},
\]
and no lower component. This is equivalently the $\ell=2$ specialization of the angular expansion in \cite[Eqs.~(1.3)--(1.4)]{mst}. First-order perturbation of the simple eigenvalue gives $E'(0)=-8/3$. At second order the direct $-\cos^2\theta$ term contributes $-(4/9+5/63)$ and the $-4\cos\theta$ coupling contributes $16(5/63)/(6-12)$. Therefore
\[
 E(c)=6-\frac83 c-\frac{139}{189}c^2+O(c^3),
 \qquad
 \lambda=4-\frac{10}{3}\chi\epsilon
               +\frac{25}{378}\chi^2\epsilon^2+O(\epsilon^3).
 \label{angular}
\]
The expansion of the exact eigenvalue, rather than a polynomial approximation to the model, will enter the determinant only to the order proved here.

Consider first a fixed auxiliary complex disk $|\nu-2|\le1/10$. On the regular tails $n\ge1$ and $n\le-6$, all denominators in \eqref{coeff} are uniformly separated from zero and grow polynomially. The formulae yield constants $c_1,C_1>0$ with
\begin{equation}
 |\alpha_n|+|\gamma_n|\le C_1|\epsilon|(1+|n|),\qquad
 |\beta_n|\ge c_1(1+|n|)^2.
 \label{tailbounds}
\end{equation}
Indeed at $\nu=2$, $\epsilon=0$ one has $\beta_n=n(n+5)$, and the ratio $|n(n+5)|/(1+|n|)^2$ on the two tails is at least $6/49$. A displacement $|\nu-2|\le0.1$ changes $L(L+1)$ by at most $0.1(2|n+2|+1)+0.01$. The remaining change in $\beta_n$ is uniformly $O(|\epsilon|)$, using \eqref{angular} and the separated denominators. For sufficiently small $|\epsilon|$ one may take $c_1=1/20$. The two off-diagonal bounds follow from numerator degree at most three, denominator degree two, and $k\le1$, $|h|\le2+|\epsilon|$.

Define the tail ratios $R_n=a_n/a_{n-1}$ on the right and $L_n=a_n/a_{n+1}$ on the left (the notation $L_n$ is distinct from $L=n+\nu$):
\begin{equation}
 R_n=-\frac{\gamma_n}{\beta_n+\alpha_n R_{n+1}},\quad n\ge1,
 \qquad
 L_n=-\frac{\alpha_n}{\beta_n+\gamma_n L_{n-1}},\quad n\le-6 .
 \label{ratios}
\end{equation}
For the right side, equip sequences with norm $\|R\|_*=
\sup_{n\ge1}(1+|n|)|R_n|$. On the ball $\|R\|_*\le K_1|\epsilon|$ with $K_1\ge 2C_1/c_1$, the correction $|\alpha_n R_{n+1}|\le C_1K_1|\epsilon|^2$ implies a denominator lower bound $(c_1/2)(1+|n|)^2$, after shrinking the frequency disk by a common amount. The map preserves the ball. Subtracting two images and using both denominator bounds gives a weighted Lipschitz constant at most $4 C_1^2|\epsilon|^2/c_1^2$. It is less than $1/2$ on a common smaller disk. The left map has the same bounds with $n-1$ replacing $n+1$. Iteration from zero constructs the two infinite ratio sequences; the iterates are holomorphic in $\nu,\epsilon$ and locally uniformly convergent. They satisfy the true recurrence in their respective tails. Terminated fractions with zero terminal ratio converge to these same solutions. In particular
\begin{equation}
 |R_n|,\ |L_n|\le K_1|\epsilon|/(1+|n|)
 \label{ratioorder}
\end{equation}
on the corresponding tails. At present these are independent directions: the central matching remains to be proved.

\section{Six-site matching and exact pole cancellation}
\label{finite}
Let $d=(\nu-2)/\epsilon^2$, $\delta=d\epsilon^2$, and restrict $d$ to a fixed closed complex disk centered at $d_-=-107/210$, sufficiently small to exclude $0$ and $-d_-$. Shrink the common $\epsilon$ disk so that $|\delta|<1/10$. Use the exact tail ratios \eqref{ratios} in the equations for the finite block $n=-5,-4,-3,-2,-1,0$. Its diagonal entries are $\beta_n$ except at the endpoints, where they are
\[
 A_-=\beta_{-5}+\gamma_{-5}L_{-6},
 \qquad A_+=\beta_0+\alpha_0 R_1 .
\]
The off-diagonals are $\alpha_n$ in column $n+1$ and $\gamma_n$ in column $n-1$. Multiply rows $-3,-2$ by $\delta$. These rows correspond to $L=-1+\delta,\delta$. All poles in this finite block on the chosen $d$ disk are thus removed; factors involving $2L$ plus an odd integer remain separated. The resulting matrix entries and its determinant $Q(\epsilon,d,\chi)$ are holomorphic at $\epsilon=0$ and uniformly bounded on common parameter disks. For nonzero $\epsilon$ in the chosen disk this row scaling is invertible on the finite system.

\subsection{Endpoint diagonals}
Using \eqref{coeff} and \eqref{ratioorder}, the right tail at $n=1$ and left tail at $n=-6$ have initial expansions
\[
 R_1=\epsilon\left(\frac{5ik}{6}-\frac{5\chi}{9}\right)
        +O(\epsilon^2),\qquad
 L_{-6}=\epsilon\left(\frac{5ik}{6}-\frac{5\chi}{9}\right)
        +O(\epsilon^2).
\]
For example, $\beta_1\to6$, while the leading $\gamma_1$ comes from $L=3$ and $h=-2\chi$. Similarly $\beta_{-6}\to6$ and the leading $\alpha_{-6}$ uses $L=-4$. Both $\alpha_0$ and $\gamma_{-5}$ are $\epsilon(3ik+2\chi)/21+O(\epsilon^2)$. Thus both endpoint corrections are
\[
 \alpha_0 R_1,\ \gamma_{-5}L_{-6}
 =-\left(\frac{5k^2}{42}+\frac{10\chi^2}{189}\right)\epsilon^2
    +O(\epsilon^3).
\]
By \eqref{angular}, each linear term in the endpoint diagonal cancels, and before tail correction its second-order coefficient is $\pm5d+8/3-25\chi^2/378$ (plus sign at $0$). Using $k^2+\chi^2=1$ gives
\begin{equation}
 A_- = \left(\frac{107}{42}-5d\right)\epsilon^2+O(\epsilon^3),
 \qquad
 A_+ = \left(\frac{107}{42}+5d\right)\epsilon^2+O(\epsilon^3).
 \label{ends}
\end{equation}

\subsection{Central cancellation}
Set $X=-\lambda-2+\epsilon^2+\epsilon h=-6+O(\epsilon)$ and $Y=\epsilon h(4+\epsilon^2)=O(\epsilon)$. The scaled diagonal entries of the two central rows are exactly
\begin{align}
 B_1&=\delta(X-\delta+\delta^2)+Y/(\delta-1),\\
 B_2&=\delta(X+\delta+\delta^2)+Y/(\delta+1).
 \label{bcentral}
\end{align}
Their mutual off-diagonal product, including both row scalings, is
\begin{equation}
 P_{12}=\frac{\epsilon^2((\delta-2)^2+\epsilon^2)
 ((\delta+2)^2+\epsilon^2)(k^2\delta^2+h^2)}{(2\delta+1)(2\delta-1)}
       =-Y^2+O(\epsilon^6).
 \label{product}
\end{equation}
The last equality follows by expanding the even polynomial factors in $\delta$, since $\delta=O(\epsilon^2)$. In the product $B_1B_2$, the apparently leading terms involving $Y\delta X$ have opposite signs and cancel up to $O(\epsilon^5)$: their sum includes the factor
$1/(\delta-1)+1/(\delta+1)=2\delta/(\delta^2-1)$. The $Y^2$ contribution is $-Y^2/(1-\delta^2)=-Y^2+O(\epsilon^6)$. The remaining diagonal product is $\delta^2 X^2+O(\epsilon^5)$. Hence
\begin{equation}
 B_1B_2-P_{12}=36 d^2\epsilon^4+O(\epsilon^5).
 \label{cancel}
\end{equation}
This is a coupled cancellation of the true central rows, not a bound on their separate unscaled ratios. It holds uniformly even as $h$ becomes small.

\subsection{The full determinant}
The two intermediate regular diagonals at $n=-4,-1$ are $-4+O(\epsilon)$ and uniformly invertible on a smaller disk. Their neighboring entries have the following orders, read directly from \eqref{coeff} on the scaled matrix:
\[
\begin{array}{c|cc}
 \text{edge} & \text{upper entry} & \text{lower entry}\\ \hline
 (-5,-4)&O(\epsilon)&O(\epsilon^3)\\
 (-4,-3)&O(\epsilon)&O(\epsilon^3)\\
 (-2,-1)&O(\epsilon^3)&O(\epsilon)\\
 (-1,0)&O(\epsilon^3)&O(\epsilon)
\end{array}
\]
For instance the suppressed $\gamma_{-4}$ and $\alpha_{-1}$ have factors $(L+2)^2+\epsilon^2$ and $(L-1)^2+\epsilon^2$, respectively; the suppressed scaled entries $\delta\gamma_{-3}$ and $\delta\alpha_{-2}$ instead carry the row factor $\delta$ and their original coefficients are regular. These orders are upper bounds, not nonvanishing assumptions. Eliminating $-4,-1$ by their exact scalar pivots changes each endpoint and central diagonal by $O(\epsilon^4)$ and does not change the central mutual entries. Since $B_1,B_2=O(\epsilon)$, the central determinant changes by at most $O(\epsilon^5)$. The new off-diagonal coupling products between each endpoint and its adjacent central site are $O(\epsilon^8)$, because the effective entries on the two directions are $O(\epsilon^2)$ and $O(\epsilon^6)$.

The remaining four-site tridiagonal determinant equals the product of its endpoint diagonals and central determinant, plus terms using these new coupling products. A term using one new product is $O(\epsilon^8)$ times the remaining endpoint $O(\epsilon^2)$ and central diagonal $O(\epsilon)$, hence is $O(\epsilon^{11})$; a term using both is $O(\epsilon^{16})$. This follows directly from the tridiagonal determinant expansion. Restoring the two eliminated pivots $16+O(\epsilon)$, \eqref{ends}--\eqref{cancel} now give
\begin{equation}
 Q(\epsilon,d,\chi)=
 \epsilon^8\,576d^2\left[\left(\frac{107}{42}\right)^2-25d^2\right]
             +O(\epsilon^9).
 \label{det}
\end{equation}
This calculation retains the matched infinite tails and both central resonances. In particular it establishes a removable factor $\epsilon^8$ on a common complex disk, without assuming an invertible finite block at zero frequency.

\section{Actual branch and bilateral minimality}
By holomorphy and \eqref{det}, $Q/\epsilon^8$ extends holomorphically through $\epsilon=0$ and has the uniform form $P(d)+O(\epsilon)$ with
\[
 P(d)=576d^2\left[\left(\frac{107}{42}\right)^2-25d^2\right].
\]
The root $d_-$ is simple and nonzero. Choose the fixed disk about it so its boundary contains no zeros of $P$, and its closure contains no other roots. The positive minimum of $|P|$ on this boundary dominates the uniform remainder for sufficiently small $|\epsilon|$. Rouch\'e's theorem gives exactly one root, counted with multiplicity, inside the disk for every $\chi\in[0,1]$. Factoring $P(d)$ as $(d-d_-)$ times an analytic function bounded from zero on the disk, the equation $Q/\epsilon^8=0$ implies
\[
 |d(\epsilon,\chi)-d_-|\le C|\epsilon|.
\]
This is \eqref{estimate}, and the frequency radius and constant do not shrink when $\chi$ approaches one.

The root is real for real $\epsilon$. Indeed, $\lambda$ is then real by self-adjointness of the angular operator; $\beta_n$ and the products $\alpha_n\gamma_{n+1}$ are rational functions of $\nu$ with real coefficients. For the products this follows by pairing the factors $k(L+1)+ih$ and $k(L+1)-ih$; the factors involving $\epsilon^2$ are real polynomials. The endpoint corrections inherit conjugation symmetry: for example $\alpha_0 R_1=-\alpha_0\gamma_1/(\beta_1+\alpha_1R_2)$, and finite terminated fractions express each such product by the same rational entries. Convergence of the infinite fractions preserves the symmetry. The scalar row scaling multiplies the determinant by $\delta^2$, which also respects it. Thus $Q/\epsilon^8$ has conjugate roots in the disk, which is centered on the real axis. Uniqueness gives $d=\overline d$.

For real, nonzero, sufficiently small $\epsilon$ and $\chi<1$, we have $-1/10<\nu-2<0$. Every denominator in \eqref{coeff} is nonzero, and all $\alpha_n,\gamma_n$ are nonzero: shifted integer factors avoid their real zeros, the quadratic factors containing $\epsilon^2$ are strictly positive, and the remaining linear factors have nonzero real part because $k>0$ and neither $L$ nor $L+1$ vanishes. Since $\delta\ne0$, the row scaling is invertible. A nonzero null vector of the finite matched system exists by \eqref{det} and the root construction. Its first and last components cannot vanish: a zero at either end and the corresponding nonzero off-diagonal coefficient force the next component to vanish, then every component in that block. In particular $a_0\ne0$, so normalize it to one. Extend the finite sequence on both ends by the exact ratios \eqref{ratios}; those ratios are nonzero on the physical real branch and satisfy \eqref{rec}, including the matching rows by construction.

Finally the extended sequence is genuinely minimal, not merely a solution of a finite determinant. On the right tail $a_n/a_{n-1}=O(1/n)$, and at fixed $\chi<1$ and nonzero $\epsilon$, the leading coefficient asymptotics in \eqref{coeff} imply $\gamma_n/\alpha_n\to-1$ as $n\to+\infty$. For an independent solution $b$, the discrete Wronskian
$W_n=a_n b_{n+1}-a_{n+1}b_n$ is nonzero, with
$W_n=(\gamma_n/\alpha_n) W_{n-1}$ by the recurrence. The increments
\[
 \Delta_n=\frac{b_{n+1}}{a_{n+1}}-\frac{b_n}{a_n}
       =\frac{W_n}{a_n a_{n+1}}
\]
satisfy
\[
 \left|\frac{\Delta_{n+1}}{\Delta_n}\right|
   =\left|\frac{\gamma_{n+1}}{\alpha_{n+1}}\frac{a_n}{a_{n+2}}\right|
     \longrightarrow\infty .
\]
Consequently the successive increments eventually grow by at least a factor four. The last increment dominates the sum of all preceding increments (their geometric sum is at most a third of its magnitude, apart from a fixed initial sum), and $|b_n/a_n|\to\infty$. Thus $a_n/b_n\to0$. Reverse the lattice direction for the left tail, using $L_n=O(1/|n|)$ and the reversed off-diagonal ratio also tending to $-1$. This proves minimality at both ends, pointwise at each subextremal spin; no uniform positive lower bound on $k$ was required. Theorem~\ref{main} follows.

\section{Relation to monodromy and scope}
The known monodromy characterization \cite[Sec.~IV]{nasipak} identifies the multipliers of the two convergent Coulomb solutions by $e^{\pm2\pi i\nu}$. Our branch is compatible with this exact relation. In particular, in the physical variable $x$ the circuit $|x-1|=4$ surrounds both horizons, with $|D|\ge15$ uniformly. The fundamental matrix of \eqref{radial} on this fixed circuit depends holomorphically on $\epsilon$ with uniform bounds (the first-order system and its Picard series are uniformly bounded there). Liouville's formula gives its determinant as $\exp[-(s+1)4\pi i]=1$. The opposite orientation used at infinity gives the inverse up to conjugacy and hence the same trace. The theorem and the exact monodromy relation give the uniform trace jet $2-4\pi^2(107/210)^2\epsilon^4+O(\epsilon^5)$. This offers an independent analytic consistency check. The proof of existence above does not infer a bilateral minimal sequence from a trace formula alone.

The result is confined to the stated gravitational mode, real sufficiently small nonzero frequency, and subextremal spin. The scaled recurrence coefficient bounds have an endpoint limit, but we do not assert a minimal recurrence at $\chi=1$, where the horizon chart degenerates. Neither a sharp frequency radius, an all-mode estimate, a normalized horizon-to-infinity amplitude, nor a Love-number or nonlinear tidal-response conclusion follows. The essential uniform step is the pole-removed six-site matching determinant, not a new computation of the known fixed-spin coefficient.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research, proof checking and manuscript preparation. Human checking and understanding cover some, but not all, parts of the work; comprehensive human verification is not claimed.


\begin{thebibliography}{9}
\bibitem{mst}
S. Mano, H. Suzuki, and E. Takasugi,
\emph{Analytic solutions of the Teukolsky equation and their low frequency expansions},
Prog. Theor. Phys. \textbf{95}, 1079--1096 (1996),
\href{https://arxiv.org/abs/gr-qc/9603020}{arXiv:gr-qc/9603020}.
\bibitem{sasaki}
M. Sasaki and H. Tagoshi,
\emph{Analytic black hole perturbation approach to gravitational radiation},
Living Rev. Relativity \textbf{6}, 6 (2003),
\href{https://doi.org/10.12942/lrr-2003-6}{doi:10.12942/lrr-2003-6}.
\bibitem{nasipak}
Z. Nasipak,
\emph{Connecting scattering, monodromy, and MST's renormalized angular momentum for the Teukolsky equation in Kerr spacetime},
Class. Quantum Grav. \textbf{42} (2025),
\href{https://arxiv.org/abs/2412.06503}{arXiv:2412.06503v2}.
\end{thebibliography}
\end{document}